\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,graphicx,xcolor}
\definecolor{ink}{HTML}{164C68}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The strong Hanani-Tutte theorem on the Klein bottle},pdfauthor={Li Haoye},
pdfsubject={Preprint v1. Topological graph theory}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem*{propW}{Proposition W}
\newcommand{\PP}{\mathbb{R}P^2}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\crs}{\operatorname{cr}_{S^2}}
\newcommand{\ax}[1]{\langle #1\rangle}
\title{\bfseries The strong Hanani--Tutte theorem\\on the Klein bottle}
\author{Li Haoye}
\date{\small Preprint v1 \qquad 16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a finite simple graph embeds in the Klein bottle whenever it has a drawing there in which every two independent edges cross an even number of times. Two disjoint cycles in the nonzero isotropic homology class allow us to cut the surface into annuli and use the unified planar Hanani--Tutte theorem. In the absence of such a pair, cycles odd in any one crosscap coordinate pairwise intersect. We use the two paths theorem to find a three-vertex separation with one side balanced in one coordinate. Two gluing constructions then suffice. When that side consists of stars, the parity of independent crossings in a subdivision of $K_{3,3}$ determines which paths can be used for gluing.
\end{abstract}


\section{Introduction and preliminaries}
The strong Hanani--Tutte problem asks when parity information about crossings of disjoint edges detects embeddability. On the sphere one can even prescribe the rotations at certain vertices \cite{plane}. On the projective plane the ordinary strong theorem holds \cite{projective}, as it does on the torus \cite{torus}. The Klein bottle $N_2=\PP\mathbin{\#}\PP$ has two crosscaps. The difficulty in treating them separately is that disjoint cycles can use both crosscaps and still have zero intersection number.

A drawing places distinct vertices at distinct points and represents each edge by a simple arc with the prescribed ends. Edge interiors avoid vertices. There are finitely many interior intersections, all transverse double crossings. A pair may cross repeatedly. Edges with no common end are \emph{independent}. A drawing is \emph{independently even} if each independent pair crosses evenly. There is no condition on adjacent edges.

\begin{theorem}\label{main}
Every finite undirected simple graph admitting an independently even drawing on the Klein bottle embeds in the Klein bottle.
\end{theorem}

An embedding has no interior crossings. It need not be cellular or preserve the vertex positions, rotations, edge signatures or homotopy classes of the drawing. The theorem includes disconnected graphs, isolated vertices and the empty graph. The converse follows by taking the embedding itself. An embedding on the sphere or on $N_1=\PP$ suffices, since unused crosscaps can be inserted away from the graph.

\paragraph{Plan of the proof.}
Section~\ref{two} deals with the exceptional pair of cycles just mentioned. Section~\ref{conn} reduces a hypothetical obstruction to a 3-connected graph. The structural lemma of Section~\ref{struct} locates a suitable separation. Sections~\ref{glue} and~\ref{finish} give the gluing operations and finish the proof. Appendices~A--E prove the structural lemma using Sections~1--3 and~5 only. The argument uses no obstruction list or computer enumeration.

\subsection{Topological conventions and inputs}
We use two forms of the Hanani--Tutte theorem.
\begin{itemize}
\item In an independently even plane drawing, suppose every pair of incident edges at each vertex in a set $W$ crosses evenly. There is a plane embedding preserving the cyclic orders at all vertices in $W$ simultaneously \cite[Theorem~1]{plane}. We use this also on the sphere, with a common orientation. Taking $W$ empty gives the ordinary planar theorem.
\item Every graph with an independently even drawing on $N_1$ embeds in $N_1$ \cite[Theorem~1]{projective}.
\end{itemize}

We use the classification of compact surfaces, the mod-two intersection form and elementary plane topology. The local operations below can be made in disks and narrow strips. To see why no smoothness assumption on the given drawing is needed, subdivide at crossings and preserve a small transverse cross there. At each ordinary vertex choose initial subarcs in a coordinate disk. Take a smaller concentric closed disk missing the compact remainders and all nonincident edges. Replace the part of each subarc up to its last exit from the smaller disk by a radius. All replacements are homotopic relative to their ends in the larger disk. Take the coordinate disks disjoint. The remaining segments between disks are disjoint compact arcs. In disjoint narrow neighborhoods approximate them, relative to their ends, by piecewise smooth arcs in general position outside the disk interiors. Sufficiently close approximations are homotopic relative to the ends, for example by short geodesics. Restore the crosses. For embeddings we use the usual disk and band neighborhoods of finite embedded graphs.

Whenever an operation creates a self-crossing, smooth it in a small disk by the one of the two noncrossing pairings that retains a single arc between the original ends. This reverses the intervening portion if necessary and discards no outside portion. It preserves mod-two relative homology and all crossing parities with other edges. Repeat until the arc is simple.

\subsection{Crosscap coordinates}
Use the two crosscap cores as a basis of $V=H_1(N_2;\FF)$. Write
\[
 a=(1,0),\qquad b=(0,1),\qquad t=a+b,\qquad
 u\cdot v=u_1v_1+u_2v_2 .
\]
The dot product is the intersection form. All parity calculations are over $\FF$. A cycle is simple. For a subgraph $J$ of the fixed drawing let $H(J)$ denote the span of its cycle classes. Vertex-disjoint subgraphs satisfy
\begin{equation}\label{orth}
 H(J_1)\perp H(J_2),
\end{equation}
since all crossings between a cycle in each are crossings of independent pairs.

Represent the drawing by a spherical drawing with edge labels $h_e\in V$. The sum of the labels on a cycle is its class. For independent edges,
\begin{equation}\label{dot}
 \crs(e,f)\equiv h_e\cdot h_f\pmod 2 .
\end{equation}
Indeed, represent the crosscaps by holes with antipodal boundary identifications. Record passage parities as the two labels. Fill the holes by disks and reconnect each passage by a diameter. Each pair of passages through the same crosscap contributes one new crossing after a generic perturbation. The passage counts for closed curves are their intersections with the two cores. See also \cite[Eq.~(1)]{rank}.

\paragraph{Switching.}
For arbitrary potentials $d_v\in V$, we may replace $h_{uv}$ by $h_{uv}+d_u+d_v$. At vertex $v$, for every nonincident edge $f$ with $d_v\cdot h_f=1$, take a finger from $f$ along parallel tracks around $v$ and back. This toggles precisely its crossing parities with the star at $v$. Use the current labels at each step. Thus \eqref{dot} is maintained and cycle sums are unchanged. Switching makes every label on any chosen spanning forest zero. Each remaining edge of that subgraph then carries its fundamental cycle class. In particular a coordinate is \emph{balanced} (zero on every cycle) exactly when its edge values are sums of vertex potentials at the two ends.

\paragraph{Discarding coordinates.}
If we can replace the labels by zero or one coordinate while preserving all independent dot products, the graph embeds on the sphere or on $N_1$, respectively. For zero coordinates apply the planar theorem directly. For one coordinate, route each edge labeled $1$ on parallel tracks to a new crosscap and back, traversing it once. Outside the crosscap the new crossings occur in pairs. Give each passage a separate small boundary interval for its two ends. Within the M\"obius band choose an arc crossing the core once, obtained by moving the ends of an interval fiber along the boundary. Close it by its own boundary interval. Each closure represents the core and the closing intervals add no mutual intersections. Thus two distinct passages meet oddly, canceling the spherical parity. Smooth self-crossings and apply the projective-plane theorem. Compare \cite[Definition~3 and Lemma~4]{projective}.

\begin{lemma}[Star rule]\label{star}
If $H(J-v)=0$, then $J$ is planar. If $H(J-v)$ lies in a coordinate axis, then $J$ embeds in $N_1$. Both assertions also hold with $J$ in place of $J-v$ in the hypotheses.
\end{lemma}
\begin{proof}
Normalize on a spanning forest of $J-v$. Each coordinate to be dropped is supported on the star at $v$, which contains no independent pair. Without a deleted vertex the unwanted coordinates vanish everywhere.
\end{proof}

\subsection{Minors and auxiliary paths}
Independent evenness is preserved under taking minors. For contraction of $uv$ into $v$, extend each other edge $uw$ along a parallel copy of $uv$. Every surviving edge independent of the resulting $vw$ avoided $u,v,w$ and hence crossed each of $uw,uv$ evenly. All moved edges share an end. Perturb, smooth, and discard loops and redundant parallel edges. Deletions are immediate.

We may similarly replace a path through discarded vertices by a new edge. Each retained edge independent of the new edge is independent of every segment. A tree with three specified leaves and all other vertices in the discarded part can be reduced to a three-edge star by suppressing degree-two vertices. We call such a subdivided star a \emph{tripod}. Alternatively, two edges with a common end can follow parallel copies of two paths in the tree. No path may pass internally through the third retained terminal. The new labels are the sums along the paths, by relative homology, or directly by bilinearity in \eqref{dot} on the sphere. In particular the same original labels may be used in calculations on both sides of a separation.

Suppose Theorem~\ref{main} fails. Choose a minor-minimal counterexample $F$ and fix an independently even drawing of it. Every proper minor embeds in $N_2$. No connectivity restriction is imposed in making this choice.

\section{Two disjoint cycles of class \texorpdfstring{$t$}{t}}\label{two}

\begin{lemma}\label{annuli}
If an independently even drawing on $N_2$ contains vertex-disjoint cycles $C,D$ both representing $t$, its graph embeds in $N_2$.
\end{lemma}
\begin{proof}
We adapt the operations on even edges and cycles in \cite[Sections~3.2--3.3]{torus}. The surface obtained by cutting and the boundary identifications will be determined here.

\paragraph{Making cycle edges even.}
Call an edge even if it crosses every other edge evenly. At each vertex of a cycle we can make both incident cycle edges even. Number their ends $1,2$ and the others $i>2$. Prescribe parity changes $d_{ij}$ for pairs involving $1$ or $2$. Cut the old and new cyclic orders to obtain linear orders, and write $u_{ij}$ for the inversion bit of the pair. A permutation of strands in an annulus about the vertex, with $s_i$ additional turns of strand $i$ about the center, changes each parity by $u_{ij}+s_i+s_j$. Indeed a permutation can be drawn by successive adjacent swaps, and a full turn crosses each other strand once modulo two. Place each $i>2$ in the sector between $1,2$ that gives
\[
 u_{12}+u_{1i}+u_{2i}=d_{12}+d_{1i}+d_{2i}.
\]
The left side measures the change of cyclic orientation of the triple, so the choices are independent. Set $s_1=0$ and $s_j=d_{1j}+u_{1j}$ for $j>1$. These choices realize all prescriptions. Simplicity ensures that adjacent edges share only one end, so prescriptions in different disks are compatible.

\paragraph{Clearing the first cycle.}
Make the edges of $C$ even. Leave out one edge $e$ and root the remaining path. Working away from the root, partially contract each tree edge $g$ by pulling its child very close to its parent, leaving a short uncrossed edge. Extend the other edges at the child back along parallel tracks following $g$. In the old child disk cut the cyclic order at $g$ and lay the remaining ends in that linear order along the mouth of the strip. At the new position use the order transported by the strip itself. The short edge enters the original sector at the parent. No crossings are required in the end disks.

Keep all old transverse pieces in the long strip fixed, including those belonging to moved edges. For a moved edge $f$ and a stationary edge $h\ne g$ the increment in crossing parity is $\operatorname{cr}(g,h)$ modulo two. If $f,h$ both move it is $\operatorname{cr}(g,h)+\operatorname{cr}(g,f)$, since the tracks are disjoint. These increments vanish. Previously cleared tree edges stay in the end disks. For a cycle through $g$, the lost portion of $g$ cancels the new parallel portion of its neighbor in mod-two homology. For a cycle through the child avoiding $g$, the two added portions cancel. Smooth self-crossings as before. Thus $C$ is now simple and only its even edge $e$ can have crossings.

For each edge $f$ crossing $e$, pair its intersections consecutively in their order along the interval $e$. Cut $f$ there and join the paired ends on each side separately, close to $e$. Each change adds the boundary of a narrow rectangle avoiding all vertices. It preserves relative homology and crossing parity with every other edge, counting all components of the modified $f$. In particular a transverse strand through the rectangle contributes twice. Use successively narrower strips to avoid strands already cleared. The result for $f$ is one arc between its ends and possibly some closed components.

A simple closed curve of nonzero mod-two class is nonseparating. Thus in the complement of $C$ we can join each closed component to its arc along two parallel tracks. Smooth any self-crossings. This preserves all relevant parities and cycle classes. Now $C$ is free of crossings and $D$ still represents $t$.

\paragraph{Clearing the second cycle.}
Since $t\cdot t=0$, the simple curve $C$ is two-sided. Cutting along it gives a connected compact surface of Euler characteristic zero with two boundary circles, hence an annulus. Edges formerly adjacent at a vertex of $C$ may become independent upon cutting. We impose no parity requirement on such new pairs yet. None involves an edge of $D$.

Make the edges of $D$ even and partially contract as above, away from $C$. The resulting simple curve $D$ still represents $t$ in $N_2$, so it cannot bound a disk in the annulus. It separates the annulus into two annuli. Pair intersections along its last edge as before. The interior of each resulting end-to-end arc lies on one side. All closed components avoid both boundary cycles. Rejoin those on the side of their own arc by double tracks on that side, and discard the others. For two arcs retained on the same side, both sets of discarded components are on the opposite side. Their mutual intersection number is zero, since closed curves in an annulus have zero mod-two intersection. They miss both retained arcs. Arcs on opposite sides have disjoint interiors. Each annulus contains just one copy of each vertex of $C$ and $D$, so the newly independent pairs mentioned above cannot occur within it. Each drawing is therefore independently even.

\paragraph{Recovering the boundary orders.}
Cap both boundaries of each annulus by disks. In each cap add an uncrossed star from its center to every boundary vertex. Apply the unified planar theorem to the two centers simultaneously on this sphere. In the resulting embedding delete the cycle edges and excise open disk neighborhoods of the two stars. At each leaf the remaining incident ends occupy one boundary interval. Gather them to a marked point in a collar, retaining a mark even for an empty interval. Restore the cycles along the boundary.

Read around the star disks with their induced orientations. The leaf orders are the rotations at their centers. Passing to the boundary orientations of the remaining annulus reverses both orders together. Thus with a single choice of orientation on each sphere, both marked boundaries match those of the original annulus by orientation-preserving maps. These extend simultaneously over the annulus. For instance lift both circle maps to increasing real homeomorphisms commuting with unit translation and interpolate linearly in the height coordinate. Glue the annuli by the original identifications, with the two copies of each cycle edge identified. This recovers the Klein bottle and embeds the graph.
\end{proof}

\section{Coordinate separation and connectivity}\label{conn}
In $F$ no two vertex-disjoint cycles can both have a $1$ in the same coordinate. Otherwise \eqref{orth} forces both to have a $1$ in the other coordinate as well, contrary to Lemma~\ref{annuli}. We call this the \emph{coordinate separation property}. In particular a cycle witnessing one coordinate in a subgraph forces that coordinate to be balanced on every vertex-disjoint subgraph.

\begin{lemma}
The graph $F$ is $3$-connected.
\end{lemma}
\begin{proof}
Graphs on at most three vertices are planar. If $F$ is not 3-connected, take a smallest separating set $S$ of size $k\le2$, empty for a disconnected graph. Partition the components of $F-S$ into two nonempty families and add $S$ back to each to obtain induced sides $A,B$. Complete $S$ to a clique on both sides, giving $A^+,B^+$. Only for $k=2$ can an edge $xy$ be missing. In this case $F$ is 2-connected and every component meets both terminals by edges. Supply $xy$ along a path through the other side. Thus both completions are proper minors, and retain the drawing on the original edges.

If both completions embed in $N_1$, take the connected sum of these two projective planes. If one is planar, take a connected sum of its sphere with $N_2$ carrying the other completion by minimality. In either case remove an open disk from each surface. For $k=0$ its closure misses the graph, for $k=1$ it meets only the common vertex, and for $k=2$ it meets the graph precisely along $xy$ including its ends. Match the marked parts and delete $xy$ if it was added.

Otherwise say $A^+$ cannot embed in $N_1$. Partition $S=X\sqcup Y$ with each part of size at most one. For each coordinate $A^+-X$ has a cycle witnessing that coordinate, by Lemma~\ref{star}. Neither witness uses an added edge, as then each part deletes one end. Since $A-X$ and $B-Y$ are vertex-disjoint, coordinate separation yields
\[
 H(B^+-Y)=H(B-Y)=0 .
\]
Thus $B^+$ is planar, giving the second gluing above, a contradiction.
\end{proof}

\section{The structural lemma}\label{struct}
For a three-vertex cut $S$, temporarily remove all edges within $S$. A \emph{bridge} consists of one component of $F-S$, its edges to $S$, and the vertices of $S$. Its interior is that component. Every bridge touches all three terminals, by 3-connectivity. A group of bridges means their union, and its private vertices are the vertices outside $S$.

\begin{lemma}[Balanced side]\label{balanced}
There are a three-vertex cut $S$ and a group $A$ of bridges with at least two private vertices and at least one bridge outside the group such that, after possibly interchanging the coordinates,
\begin{equation}\label{bal}
 H(A)\subseteq\ax{b}.
\end{equation}
\end{lemma}

The condition includes cycles using several bridges. We defer the proof to Appendices~A--E to separate the graph-theoretic argument from the two topological constructions it needs. Neither construction assumes \eqref{bal}.

\section{Two ways to glue across a three-vertex cut}\label{glue}
Let $S=\{x,y,z\}$. Divide the bridges into two nonempty groups $A,B$, still omitting terminal edges. We will sometimes regroup them.

\subsection{Gluing along a star}\label{Y}
Let $A^Y$ denote $A$ with a new center joined to the three terminals, and define $B^Y$ similarly. Every opposite bridge supplies a tripod. Choose one edge from each terminal into the interior and take a minimal tree in the interior joining their inner ends. Adding the three chosen edges gives the required tree even if some inner ends coincide. Hence both augmentations are minors and inherit independently even drawings unchanged on the original side.

If $H(A)$ lies in a coordinate axis then $A^Y$ embeds in $N_1$, by deleting the new center in Lemma~\ref{star}. If $H(A)=0$ it is planar. The same holds for $B$. If both augmentations embed in $N_1$, remove an open disk neighborhood of the new star in each embedding. Gather the remaining ends at each leaf to a marked boundary point as in Lemma~\ref{annuli}. Any matching of three marked points extends to a circle homeomorphism. Glue the two punctured projective planes to obtain $N_2$. The three intervals of the seam accommodate all desired terminal edges.

In particular, if $A$ has at least two private vertices and $H(A)=0$, no information about $H(B)$ is needed. Replace all of $A$ by one star, retaining $B$ and all original terminal edges. The result is a proper minor, since a tripod in $A$ supplies the star and the vertex count drops. Embed it in $N_2$. Replace the star disk by the closed disk obtained from a spherical embedding of $A^Y$ by excising its star. Match the three terminals. This contradicts minimality.

\subsection{Gluing along a path}\label{P}
Assign $yz$, if present, to one side. Leave out the other terminal edges and add the path $P=yxz$ to each side.
\begin{lemma}\label{path}
If one augmented side is planar and the other embeds in $N_1$, then $F$ embeds in $N_2$.
\end{lemma}
\begin{proof}
In each embedding remove an open disk neighborhood of the tree $P$. The remaining ends at $y$ and $z$ occur in one cluster each. At $x$ there are two clusters, one on either side of the path. Gather each cluster in order to one point in a collar, marking even empty clusters. Both boundaries now read
\[
 y,\quad x_0,\quad z,\quad x_1 .
\]
Join them by an annulus with disjoint radial edges matching equal marks. The surface is currently the connected sum of a sphere and a projective plane, hence $N_1$. Join the midpoints of the two $x$-radii along the waist of the annulus, taking the arc through the $y$-radius. It crosses just that radius once. Draw any required $xy,xz$ on the free boundary intervals from $y$ to $x_0$ and from $x_0$ to $z$ at one end.

\begin{figure}[htbp]
\centering
\includegraphics[width=.88\linewidth]{seam.pdf}
\caption{The joining annulus cut open between $z$ and $x_1$. Identify the dashed ends. Replacing a disk at the single crossing by a M\"obius band separates the waist arc from the $y$-radius.}
\label{fig:seam}
\end{figure}

Replace a small disk at that crossing by a M\"obius band. Two different interval fibers have alternating ends on its boundary, so they connect the prescribed pairs disjointly. The surface is now $N_2$. Contract the $y$- and $z$-radii and the tree formed by the two $x$-radii and the joining arc. This gives $F$.
\end{proof}

After assignment of $yz$ a sufficient condition is
\begin{equation}\label{pathcond}
 H(A-x)=0,\qquad H(B-x)\subseteq\ax{a}.
\end{equation}
Indeed the opposite tripods supply the two edges of $P$ on each side. Deleting $x$ removes both, and Lemma~\ref{star} applies. Each new edge shares an end with $yz$. One may also exhibit a planar embedding of an augmentation directly.

\section{Eliminating the balanced side}\label{finish}
Use Lemma~\ref{balanced} and switch the names of the coordinates if needed. We can take a smaller nonempty group from the balanced side as $A$ and put all remaining bridges in $B$. Then \eqref{bal} still holds.

\subsection{A bridge with at least two private vertices}
Take that bridge alone as $A$. Section~\ref{Y} forces $H(A)=\ax{b}$. Put $I=A-S$, which is connected. If $I$ contains a nonzero cycle, its class is $b$ and it misses all of $B$. Then \eqref{orth} gives $H(B)\subseteq\ax{a}$, and gluing along a star finishes the proof in this case.

Thus $H(I)=0$. Call $s\in S$ active if $I$ together with $s$ and its edges to $I$ contains a nonzero cycle. Normalize a spanning tree of $I$ and one edge from each terminal to $I$. All internal edges have label zero. Every remaining edge reads off a fundamental cycle using just its own terminal. Thus some terminal is active.

If $x,y$ are active, take a $b$-cycle through each that avoids the other two terminals. By \eqref{orth},
\[
 H(B-x),\ H(B-y)\subseteq\ax{a}.
\]
The intersection $B-\{x,y\}$ is connected, since every bridge touches $z$. The union is $B$ because terminal edges are absent. The two potentials for the second coordinate differ by a constant on the intersection. Adjust that constant to merge them. Then $H(B)\subseteq\ax{a}$, so again the star construction applies.

If only $x$ is active, the normalization gives $H(A-x)=0$. Assign $yz$, if present, to $B$. The $b$-cycle in $I$ with $x$ misses all of $B-x$, including $yz$. This gives \eqref{pathcond}, a contradiction by Lemma~\ref{path}.

\subsection{All bridges on the balanced side have singleton interiors}
Take two of these bridges as $A$, with private vertices $u,v$, and all others as $B$. Then $A=K_{2,3}$ and $H(A)=\ax{b}$ by Section~\ref{Y}. Make the three labels at $u$ zero. The three labels at $v$ differ pairwise by elements of $\ax{b}$ and are not all equal. By switching at $v$ and naming terminals appropriately we obtain
\[
 h_{vx}=b,\qquad h_{vy}=h_{vz}=0.
\]
The two 4-cycles of $A$ using $x,y$ or $x,z$ both represent $b$.

\paragraph{The path parity claim.}
For every $y$--$z$ path $Q$ in $B$ internally avoiding the terminals,
\begin{equation}\label{forced}
 b\cdot h(Q)=1,\qquad h(Q)=\sum_{e\in Q}h_e .
\end{equation}
In fact, $B$ omits the direct edge $yz$. Hence $Q$ has a nonempty interior in a single bridge. The interior of that bridge is connected and adjacent to $x$. Join $x$ through it to an internal vertex $w$ of $Q$, meeting $Q$ only at $w$. This tripod and the two stars form a subdivision of $K_{3,3}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{tripod.pdf}
\caption{The two stars and a third tripod after suppression. The highlighted pair $vx,wy$ is the only independent pair that can contribute to the dot-product sum. The diagrams record incidences only.}
\label{fig:tripod}
\end{figure}

Restrict the spherical drawing in \eqref{dot} to the subdivision and suppress internal vertices on the arms. Smooth each resulting arc as in Section~1. Each old star edge independent of an arm was independent of every segment, so by bilinearity the arm sums still satisfy \eqref{dot}. The three arms share an end. Switch at $w$ to give $wz$ label zero. The label of $wy$ becomes the original sum $h(Q)$.

The total number of independent crossings of $K_{3,3}$ on the sphere is odd. Fix the six vertex positions by a homeomorphism and change one arc at a time. The four edges independent of the changed edge form a cycle. The change in total parity is the intersection of this cycle with the closed chain formed by the old and new arcs, hence zero. Place the parts in two consecutive blocks in convex position and draw perturbed straight chords. Each choice of two vertices in each part gives one independent crossing, for a total of nine. Now in our labeling only $vx$ and $wy$ can give a nonzero independent dot product, since $wx$ meets both. This proves \eqref{forced}.

Consider a cycle of $B-x$. If it misses $y$, it is disjoint from the 4-cycle in $A$ using $x,y$, and its second coordinate vanishes. The same holds if it misses $z$. Otherwise split it into two $y$--$z$ paths. By \eqref{forced} their second coordinates sum to $1+1=0$, even if they belong to different bridges. Thus $H(B-x)\subseteq\ax{a}$.

Assign all terminal edges to $A$. Completing the terminal triangle makes a planar triangular bipyramid, with $u,v$ on opposite sides of the triangle. In particular the direct edge $yz$ never needs to satisfy \eqref{forced}. Adding $xy,xz$ to $B$ leaves $B-x$ unchanged, so the augmentation embeds in $N_1$. Lemma~\ref{path} now gives the final contradiction. This proves Theorem~\ref{main}, subject only to Lemma~\ref{balanced}, which we prove next.\hfill$\square$

\appendix
\section{Reduction of the structural lemma to a signed graph}\label{reduction}
The following proposition is the only additional graph-theoretic assertion we need. A signing assigns a bit to every edge, with $1$ denoting a negative edge. A negative cycle has odd sum. Switching at a vertex toggles all incident signs.

\begin{propW}
Let $F$ be a simple $3$-connected graph on at least six vertices. Suppose that after deleting any three vertices the components cannot be partitioned into two families each containing at least two vertices in total. Suppose also that the neighbors of each degree-three vertex are pairwise nonadjacent. For any signing with no two vertex-disjoint negative cycles, at least one of the following holds.
\begin{enumerate}
\item The underlying graph embeds in the projective plane.
\item After switching, the negative edges are pairwise incident.
\end{enumerate}
\end{propW}

The second alternative allows an empty set, a subset of a star, or a triangle. The first imposes no condition on the signs realized by the embedding. We prove the proposition in Appendices~B--E using the two paths theorem \cite[Lemma~2]{web}. The use of a balanced spanning subgraph is motivated by \cite[p.~2]{ko}, and the strategy of exposing first a maximum matching and then the remaining ends by \cite[Sections~4 and~6]{cp}. We give the reductions in full.

Return to our minor-minimal $F$. It has at least seven vertices, since $K_6$ embeds in $N_1$ by identifying antipodal points of the icosahedral sphere. Indeed each antipodal pair has the other five pairs as its five neighbor classes. If two neighbors $x,y$ of a degree-three vertex $v$ were adjacent, embed the proper minor $F-xy$. Draw $xy$ close to $xvy$ through the sector at $v$ avoiding its third edge. The path has a disk neighborhood even on a nonorientable surface. Thus degree-three neighborhoods are independent.

\subsection{Excluding a nontrivial three-vertex separation}
Assume Lemma~\ref{balanced} fails for both choices of coordinate. We then have the following property.
\begin{quote}
$(*)$ In every group of bridges with at least two private vertices and at least one bridge outside the group, each coordinate is witnessed by some cycle. The two witnesses may differ. Terminal edges are omitted.
\end{quote}

We need one further gluing observation. If both sides are planar after adding $xy$ to each and suitably distributing $xz,yz$, embed them on two spheres. In each sphere remove two disjoint open disks, one with closure meeting the graph exactly in $xy$ and its ends, the other meeting it only at $z$ in its closure. Glue the first pair of boundaries matching $xy$. Glue the second pair matching $z$. With only one mark we may choose the identification making the closed surface nonorientable. Its Euler characteristic is zero, so it is $N_2$. Delete $xy$ if originally absent.

Suppose the components after deleting $S$ can be divided into two families each with at least two vertices. If a component $I$ has at least two vertices, take its bridge alone as $A$ and the remainder as $B$. Both satisfy $(*)$. We have $H(I)=0$, since any coordinate witnessed in $I$ is balanced throughout $B$ by coordinate separation.

For $s\in S$ let $D_s$ consist of the coordinates witnessed in $I$ together with $s$ and its edges to $I$. A spanning tree of $I$ extended by one edge to each terminal gives fundamental cycles using at most one terminal. Thus the $D_s$ cover both coordinates. By coordinate separation $B-s$ is balanced in every coordinate in $D_s$.

If only $D_x$ is nonempty, then $H(A-x)=H(B-x)=0$, the latter even with $yz$ assigned to $B$. Lemma~\ref{path} applies. If two distinct $D_p,D_q$ are nonempty, they are disjoint. Otherwise $B-p,B-q$ are balanced in a common coordinate. Their intersection is connected through the remaining terminal and their union is $B$. Merging the potentials as in Section~6.1 contradicts $(*)$. Thus we may write $D_x=\{1\}$, $D_y=\{2\}$ and $D_z=\varnothing$.

For either $J=A,B$, the first coordinate is balanced on $J-x$ and the second on $J-y$. Using the same original labels throughout, define $\alpha_J$ as the first-coordinate sum of a $y$--$z$ path in $J-x$ and $\beta_J$ as the second-coordinate sum of an $x$--$z$ path in $J-y$. These are independent of the paths chosen.

If $\alpha_A=\alpha_B$, augment each side by a star following an opposite tripod. After deleting $x$, the two remaining arms form a $y$--$z$ path whose first-coordinate sum is the opposite $\alpha$, equal to the local one. Thus the first coordinate remains balanced after deletion. Both augmentations embed in $N_1$ by Lemma~\ref{star}. Glue along the star. Equality of the $\beta$ values gives the same conclusion using the second coordinate and deleting $y$.

Otherwise the two $\alpha$ values exhaust $\FF$, as do the two $\beta$ values. Assign $yz$, if present, to the side whose $\alpha$ agrees with its first bit, and assign $xz$ by its second bit and $\beta$. Add $xy$ on both sides, using an opposite path internally avoiding $S$ if necessary. After deleting $x$, the first coordinate is still balanced, since the only possible new surviving edge $yz$ has the correct bit. Similarly the second is balanced after deleting $y$. Choose potentials separately to support the first coordinate on the star at $x$ and the second on the star at $y$. All independent dot products vanish. Thus both augmentations are planar by \eqref{dot}, and the gluing along $xy$ and $z$ applies.

If all components are singletons, each gives a star. Consider the three first-coordinate labels of each star modulo $\ax{(1,1,1)}$ in $\FF^3$. Two equal classes would give a balanced pair of stars in this coordinate, violating $(*)$. There are only four classes and at least four stars. Split the four stars into pairs. Each pair remains planar even with the whole terminal triangle added. Distribute the edges and glue along $xy$ and $z$ as before. This finishes the verification of the separation hypothesis of Proposition~W.

\subsection{Applying Proposition W}
Take the first coordinate as the signing. Coordinate separation excludes two disjoint negative cycles. The first outcome of Proposition~W contradicts the choice of $F$. In the second, apply the stated switches in the first coordinate. It contributes nothing to any independent dot product and can be dropped. The projective-plane theorem again gives a contradiction. This proves Lemma~\ref{balanced} once Proposition~W is established.

\section{Reduction to prescribed pairs in a plane graph}

We now prove Proposition~W. Throughout the proof we record signs in
$\mathbb F_2$, with $1$ for a negative edge. First we find a balanced
$2$-connected spanning subgraph of $F$. Of three internally disjoint
paths between two vertices, two have the same sign sum and hence form
a balanced cycle. Given a balanced $2$-connected subgraph that does
not yet span $F$, switch so that all its edges are positive. From a
vertex outside it take a fan of three paths to distinct vertices of
the subgraph, meeting it only at their ends. Such a fan exists by
$3$-connectivity. Two paths have equal sign sums. Together they form
an ear of sum zero, so switches at its internal vertices suffice to
make all its edges positive. Adding the ear preserves $2$-connectivity
and increases the number of vertices. Iteration proves the assertion.

After switching, let $H$ be the spanning subgraph consisting of all
positive edges and let $U$ be the set of negative edges. Thus $H$ is
$2$-connected. We shall repeatedly use the following observation.

\medskip
\noindent\textbf{Disjoint paths condition.}
For independent edges $uv,rs\in U$, there are no vertex-disjoint
$u$--$v$ and $r$--$s$ paths in $H$.
\medskip

Indeed, adding the two negative edges to such paths would give two
vertex-disjoint negative cycles. If $U$ contains no independent pair,
the second conclusion of Proposition~W holds. Otherwise fix a maximum
matching $M$ in $U$, of size $k\ge 2$. Write $T$ for the set of ends
of edges of $U$ and $T_0$ for the set of ends of edges of $M$. Every
edge of $U$ meets $T_0$, since otherwise we could enlarge $M$.

We shall first put $T_0$ on the boundary of a disk, temporarily
replacing certain parts of $H$ by cliques on at most three vertices.
We then extend the boundary requirement to $T$ and finally restore
the missing parts of $H$.

\section{Representations in a disk}

\paragraph{Bags and projections.}
A \emph{bag} is a nonempty vertex set $X$ such that $H[X]$ is connected
and the external neighborhood $N_H(X)$ has size two or three. We use
families of pairwise disjoint bags with no edge between distinct bags.
Delete their vertices and complete each neighborhood to a clique,
keeping just one copy of each edge. Call the resulting graph $K$ the
\emph{projection} and its vertices \emph{visible}. A \emph{disk
representation} consists of such a family and a plane embedding of $K$
with a specified outer face, such that each three-element bag
neighborhood bounds a triangular face. Several bags with the same
neighborhood may use the same face. We always require at least four
specified vertices to be visible on the outer face.

The projection is $2$-connected. After deleting any visible vertex,
paths in $H$ avoiding that vertex still connect the remaining visible
vertices, and each excursion through a bag can be replaced by a
clique edge. In particular, the boundary of the outer face is a simple
cycle $C$. We regard the embedding as lying in the closed disk bounded
by $C$.

\paragraph{The initial representation.}
We use the web formulation of the two paths theorem of Seymour and Thomassen
\cite[Lemma~2]{web}. If four distinct vertices $a,b,c,d$ admit no
vertex-disjoint $a$--$c$ and $b$--$d$ paths, the graph is a spanning
subgraph of an $(a,b,c,d)$-web. The base of the web is a plane graph
with outer cycle $abcd$, all inner faces triangular and every triangle
facial. At each triangle one may add a clique joined to the three
vertices of the triangle, with no other attachments.

Keep the base vertices visible. Within each added clique take the
components induced by its new vertices in the original graph as bags.
For $H$, each has at least two neighbors by $2$-connectivity. Retain
only original edges between visible vertices and the required clique
edges. Each required triangle still bounds an empty face, and the four
vertices remain on the outer face in the prescribed order. This gives
a representation for any two edges of $M$ by the disjoint paths
condition.

Here and below, deleting surplus edges of a base graph leaves every
retained outer vertex incident with the outer face. The final projection
is $2$-connected, so its outer boundary is again a simple cycle. The
cyclic order of the retained vertices is preserved up to reversal,
since a simple cycle in a disk visits points of the disk boundary in
their boundary order up to reversal.

\paragraph{Refining a bag.}
Subject to the prescribed outer vertices, minimize the total number
of vertices in bags. When we also maximize the number of outer vertices
from a given set, we perform that maximization first. Either choice
gives the following property.

\medskip
\noindent\textbf{Lifting property.}
Suppose $N_H(X)=\{a,b,c\}$, no other bag has this neighborhood, and
$u\in X$. Then there are vertex-disjoint $u$--$a$ and $b$--$c$ paths
using only edges within $X$ and edges from $X$ to its neighborhood.
\medskip

Otherwise apply the two paths theorem to this local graph with
terminals in the order $a,b,u,c$. The theorem requires no connectivity
assumption on the local graph. The web base has no chord $bc$.
Indeed, since $X$ is connected and has a neighbor at $a$, there is an
$a$--$u$ path avoiding $b,c$. Projecting its excursions through the
added cliques onto the base still gives an $a$--$u$ walk avoiding
$b,c$, impossible in the presence of the separating chord $bc$.

We may therefore insert the base in the empty face $abc$, using the
old positions of $ab,ac$ and drawing $buc$ just inside $bc$. The old
edge $bc$ can be kept until surplus edges are deleted. No other old
bag requires the face $abc$. The inner triangular faces of the new
base are available for its bags. Each new bag, taken as a component
as above, has all its neighbors in the local base, has at least two
neighbors by $2$-connectivity of $H$, and is adjacent to no old bag.
Delete unused edges, retaining every edge of every required facial
triangle. All previous outer vertices remain on the outer face, and
$u$ is now visible. This contradicts minimality, also when the number
of outer vertices from a specified set was maximized first.

\paragraph{Lifting two paths.}
We give the precise rule for using this property. The four actual
ends are distinct. A visible end represents itself, and an end hidden
in a bag may be represented by any neighbor of that bag. At most two
ends may be hidden. If two are hidden, assume for now that their bags
are distinct and have different neighborhoods. Suppose there are
vertex-disjoint paths in $K$ joining the representatives in the
required pairs. The two representatives of one pair may coincide,
giving a one-vertex path. We obtain the desired paths in $H$ as follows.

\begin{enumerate}
\item On a path with one hidden end, start at its representative and
discard the prefix up to the last vertex in the neighborhood of its
bag. Use that vertex as the new representative. On a path with two
hidden ends, take a shortest subpath joining the two neighborhoods,
orienting it to match the ends. A common vertex on the path suffices
by itself. Now each end bag's neighborhood meets its own path only at
the corresponding representative. Truncation preserves disjointness.

\item Use original edges whenever possible. For every other edge
choose a bag whose neighborhood supplies it. A bag has at most three
neighbors, so it cannot supply edges to both paths. If it supplies
two edges of one path, they share an end and are consecutive. Replace
them by a single route through the bag, omitting the intermediate
visible vertex. Thus each bag containing no prescribed end need
supply at most one internal route.

\item For an end $u$ hidden in $X$, let $a$ be its remaining
representative. Its own path uses no clique edge supplied by $X$.
If the other path does not use $X$, simply join $u$ to $a$ through
$X$. Otherwise the neighborhood must be $\{a,b,c\}$ and the other
path needs $bc$. If the neighborhood is unique, use the lifting
property for both routes simultaneously. If another bag has this
neighborhood, use it for $bc$ and reserve $X$ for $ua$. The substitute
bag contains no prescribed end and has no other task, since the first
path meets the neighborhood only at $a$ and the second avoids $a$.
\end{enumerate}

These replacements use only the indicated attachment vertices and
have disjoint interiors. We treat coincident end bags and equal
neighborhoods separately in Section~C.2.

\subsection{Attachment sets and boundary intervals}

Orient $C$ and read its arcs in that direction. For $u\in V(C)$ put
$L(u)=\{u\}$. We partition the other vertices of $H$ into groups and
define their \emph{attachment sets} as follows.

\begin{itemize}
\item Each component $W$ of $K-V(C)$ starts a group, with attachment
set $N_K(W)\subseteq V(C)$. Include in this group all vertices of
every bag with a neighbor in $W$. Since the neighbors of a bag form
a clique in $K$, all its neighbors off $C$ lie in the same $W$ and
all its neighbors on $C$ belong to $N_K(W)$.
\item For bags with all neighbors on $C$, group together precisely
those with the same neighborhood. Use this neighborhood as the
attachment set. The individual bags remain distinct.
\end{itemize}

For $u$ in a group let $L(u)$ be its attachment set. Each group has
at least two attachments by $2$-connectivity. For any $d\in L(u)$
there is an \emph{access path} in $K$ from $u$ or a representative
of $u$ to $d$ meeting $C$ only at $d$. In the first case we may take
a representative in $W$ and approach $d$ through $W$. In the second
case we may take $d$ itself as representative. Access paths for
different groups use disjoint sets of visible vertices off $C$.

\paragraph{Replacing an interval.}
Suppose all attachments of a group lie on a closed arc $[a,b]$ of
$C$, with $a,b$ its first and last attachments and with a vertex
outside the arc. Let $R$ consist of the vertices of $(a,b)$ and
all groups whose attachment sets are contained in $[a,b]$, including
groups attached only at $a,b$. Then
\[
                         N_H(R)\subseteq\{a,b\}.
\]
Indeed, the given group provides either an $a$--$b$ path with interior
in $W$ or the clique edge $ab$. The group itself has no attachment
on the complementary open arc. If $(a,b)$ contains vertices, any
other component joining the two open arcs would cross this path or
edge in the disk. The same argument excludes a chord joining the open
arcs, including any such clique edge of a bag attached entirely to
$C$. If $(a,b)$ is empty the assertion is immediate. In passing back
to $H$, every bag's attachments have already been joined into a clique
in $K$. In particular no bag that we retain is adjacent to $R$.
A retained bag adjacent to an interior vertex of the arc would belong
to a group also attached to the complementary open arc, which we just
excluded.

If $(a,b)$ contains no required outer vertex, we can put \emph{any
specified vertex $u$ of the given group} on the outer face while
keeping all required outer vertices. Clear $R$ from the representation,
place $u$ on a new outer arc $aub$, and make each component of
$H[R\setminus\{u\}]$ a bag. Its neighborhood lies in $\{a,b,u\}$
and has size at least two. Both $au$ and $ub$ occur in the new
projection. In fact the component of $H[R]$ containing $u$ must
attach to both $a,b$ by $2$-connectivity. Project paths from $u$ to
each of these attachments with all internal vertices in that
component. Each gives an original edge or an edge supplied by a new bag.

If $ab$ is a chord, the region between it and the old arc $[a,b]$
contains no interior vertex that must be kept, since components there
can attach only to this arc. If $ab$ is absent, insert it temporarily
near the cleared arc. If $(a,b)$ is empty, $ab$ was already a boundary
edge. In each case draw the new outer arc $aub$ in a narrow strip on
the exposed side of $ab$, leaving an empty triangle. Any retained
bag requiring a triangular face incident with $ab$ uses the other
side. Delete $ab$ if it is no longer needed. The required outer
vertices retain their order. For two vertex-disjoint closed arcs
these replacements can be made simultaneously, as their sets $R$
are disjoint and each has neighbors outside it only at its own ends.

\subsection{Putting the entire matching on the boundary}

We proceed by induction on the number of edges of $M$ represented
on $C$. The web theorem starts the induction with two. Suppose that
the ends of $\ell\ge2$ edges lie on $C$ and minimize the number of
hidden vertices subject to this requirement. Write the old ends in
order as $m_0,\ldots,m_{2\ell-1}$, with indices modulo $2\ell$.
Any two old pairs alternate, since otherwise two disjoint boundary
arcs would lift to forbidden paths. Consequently each pair has
exactly $\ell-1$ old ends on either open arc between its ends, and
$m_i$ is paired with $m_{i+\ell}$. Call $[m_i,m_{i+1}]$ a
\emph{basic interval}. Intervals whose indices differ by $\ell$
are \emph{opposite}.

Consider the next pair $u,v$. Suppose first that both are in one
bag or in bags with the same neighborhood $P$. Since $C$ has length
at least four and $|P|\le3$, at most two edges of $C$ have both ends
in $P$, and if there are two they share a vertex. Choose $p\in P$
meeting all such edges. Join an old pair avoiding $p$ along $C-p$.
This path needs no edge supplied by the bags in question, so it lifts
without them. In $H$ join $u,v$ within their common bag or through
$p$ using their two bags. These disjoint paths are forbidden. Hence
the lifting rule applies in all remaining cases.

The sets $L(u),L(v)$ are disjoint. Otherwise two access paths to a
common attachment give a walk between representatives meeting $C$
only there. Extract a path, possibly avoiding $C$ altogether, and
join an old pair along $C$ avoiding that attachment. Lifting gives
a contradiction. In particular $u,v$ cannot be in the same group.
For each old pair, neither of its two open arcs can meet both sets.
Indeed, we could join the new pair using the two access paths and
part of that open arc, and join the old pair along the complementary
closed arc. The access paths are disjoint off $C$ because the groups
are distinct.

We show that $L(u)$ and $L(v)$ lie in opposite closed basic intervals.
We include the argument for attachments that coincide with old ends.

\begin{enumerate}
\item A singleton attachment set consists of a new end already on
$C$, distinct from every old end. If one set were exactly an old
pair, it would meet both open arcs of any other old pair. The second
set would then be contained in that other pair, hence equal to it.
The two groups would join these alternating pairs disjointly in the
disk, each by a path internal to its component off $C$ or by a clique
edge. This is impossible.

\item For each old pair, each set therefore has a point outside
that pair. The two sets must lie in opposite closed arcs of the pair.
In particular no two points of one set lie in opposite open arcs of
any old pair. To see what this implies, place $m_i$ at integer $i$
on a circle of circumference $2\ell$. On a shorter arc between two
points, of length at most $\ell$, any interior integer has its
antipode strictly in the complementary open arc. Thus the two points
must share a closed basic interval. If one point of the set is not an
old end, its interval contains the whole set. If all are old ends,
they are pairwise consecutive and hence there are at most two,
since $2\ell\ge4$.

\item For every old pair the two intervals are on opposite sides,
as each set contains a point distinct from both ends of that pair.
Walking from one interval to another in a shorter direction crosses
at most $\ell$ old ends, all from different pairs. Changing sides for
every pair requires exactly $\ell$ steps, proving the assertion.
\end{enumerate}

For each new end still off $C$, use the first and last attachments
in its interval for the replacement of Section~C.1. The two opposite
intervals are vertex-disjoint, and the open arcs being replaced
contain no old end. This completes the induction.

\section{Extending the boundary order to all negative edges}

Among representations with $T_0$ on $C$, maximize $|T\cap V(C)|$
and then minimize the number of hidden vertices. The lifting property
still holds. Now $\ell=k$. For $p=m_i$ write $p'=m_{i+k}$ for its
mate and put
\[
                      I_p=[m_{i+k-1},m_{i+k+1}],
\]
the union of the two basic intervals incident with $p'$.

\paragraph{A restriction on attachments.}
If $pu\in U$ and $u\notin T_0$, then $L(u)\subseteq I_p$.
Indeed, for any matching pair other than $pp'$, an attachment of
$u$ on the same open arc as $p$ would let us join $u$ to $p$ by an
access path and part of that arc. The other closed arc joins the
matching pair, contradicting the disjoint paths condition after
lifting. Relabeling so that $p=m_0$, the intersection of the allowed
closed arcs is precisely
\[
                 \bigcap_{i=1}^{k-1}[m_i,m_{i+k}]
                    =[m_{k-1},m_{k+1}].
\]

\begin{figure}[htbp]
\centering
\includegraphics[width=.83\linewidth]{intervals.pdf}
\caption{Boundary restrictions for three matched pairs. Left, the opposite basic intervals $[m_0,m_1]$ and $[m_3,m_4]$ of Section~C.2. Right, the allowed arc $I_{m_0}=[m_2,m_4]$ for neighbors of $m_0$ outside the matching. Dashed lines denote pairings, not paths in the disk.}
\end{figure}

Suppose some $u\in T$ is off $C$. Let $P$ be the set of matching
ends joined by negative edges to vertices of its group. Since the
group is disjoint from $T_0$, every negative edge incident with it has
its other end in $P$. Thus $P$ is nonempty, and the group's attachment
set $L$ has at least two points and lies in $\bigcap_{p\in P}I_p$.

\subsection{An exceptional configuration for two matching edges}

When $k=2$, the negative edges cannot include a triangle $pqr$ and
an edge $cd$ disjoint from it. Suppose they do. A vertex outside
these five vertices can have negative neighbors only in $\{c,d\}$.
A negative edge to a triangle vertex would form a matching of size
three with the opposite triangle edge and $cd$. An edge to another
outside vertex would do so with any triangle edge and $cd$.

Take a cycle $C_0$ through $c,d$ in the $2$-connected graph $H$.
If $H-\{c,d\}$ is connected, join each of $p,q,r$ in this graph
to its first point on $C_0$, using a trivial path for a vertex already
on $C_0$. This is possible because $C_0$ has a vertex other than
$c,d$. Two first contacts lie on the same open $c$--$d$ arc. The
union of their access paths and this arc is connected and avoids the
opposite closed arc. Hence it joins two triangle vertices disjointly
from a $c$--$d$ path, a contradiction. The two access paths need
not be disjoint from each other.

Thus $H-\{c,d\}$ has at least two components, each attached to both
$c,d$. If two of $p,q,r$ were in one component, join them there and
join $c,d$ through another component. This again gives forbidden
paths. So $p,q,r$ lie in three distinct components. A fourth component
would remain separated from the others in $F-\{c,d\}$ by the
restriction on negative edges, contradicting $3$-connectivity.

The component containing $p$ has at most one vertex besides $p$.
Otherwise deleting $p,c,d$ separates at least two such vertices from
a side containing $q,r$, contrary to the separation hypothesis of
Proposition~W. If exactly one vertex remains in this component, its
only possible neighbors in $F$ are $p,c,d$. It must have all three
by $3$-connectivity, yet $c,d$ are adjacent. This violates the
hypothesis on degree-three vertices. The same holds for $q,r$,
leaving only five vertices in $F$, a contradiction.

\subsection{A group cannot meet two matching ends
by negative edges}

Suppose $p,r$ are distinct members of $P$. The intervals $I_p,I_r$
each cover two consecutive basic intervals. Their intersection can
contain at least two distinct points only if $p,r$ are consecutive
matching ends, or if $k=2$ and $r=p'$. Indeed, centers two steps
apart give just one common extreme point unless the circle has four
steps, and centers farther apart in both directions give no overlap.

In the exceptional case $r=p'$, negative edges from $p,r$ to two
distinct group vertices could replace $pr$ and enlarge the matching.
A common neighbor by negative edges would give a negative triangle
disjoint from the other matching edge, excluded in Section~D.1.

In the consecutive case orient the circle so that $p,r,p',r'$ occur
in this order with $p,r$ consecutive among matching ends. The
intersection is $[p',r']$. Let $a,b$ be the first and last points
of $L$ there. Suppose $w\in T$ lies on $(a,b)$. It is unmatched,
so it has a negative edge to a matching end, necessarily $p$ or $r$
by the restriction on attachments. If $wp\in U$, take a group
vertex joined by a negative edge to $r$, reach $a$ through the group
and follow $C$ backwards to $r$. Meanwhile go forward from $w$
through $b$ to $p$. If $wr\in U$, take a group vertex joined by a
negative edge to $p$, reach $b$ and go forward to $p$, while going
backwards from $w$ through $a$ to $r$. In each case the disjoint paths
lift to a contradiction.

Consequently $(a,b)$ contains no vertex of $T$. Replacing the interval
as in Section~C.1 puts $u$ on the boundary without losing any outer
vertex of $T$, contrary to maximality. Hence $P=\{p\}$.

\subsection{Separation and switching when there is a single matching end}

Let $a,b$ be the first and last points of $L$ in $I_p$. Form $R$
as in Section~C.1 and put
\[
                O=V(F)\setminus(R\cup\{a,b\}).
\]
Then $p\in O$, and the only possible matching end in $(a,b)$ is $p'$.
By maximality and the interval replacement, $(a,b)$ must contain a
vertex of $T$. Thus $|R|\ge2$, counting this vertex and $u$.

\paragraph{Claim.}
There is no negative edge $wr$ with $w\in R$ and
$r\in (O\cup\{a,b\})\setminus\{p\}$.

Suppose there is such an edge. If $r$ is unmatched, then $w=p'$.
Replacing $pp'$ by $pu,wr$ enlarges the matching, since $u$ is off
$C$ and $r$ is outside $R$. Thus $r$ is a matching end on $C$.
Since $P=\{p\}$, the vertex $w$ does not belong to the group of $u$.

First suppose $r\in[b,p)$. Reach $a$ from $u$ through its group and
go backwards on $C$ to $p$. If $w$ lies on $C$, it is in $(a,b)$.
Otherwise its group has at least two attachments, all in $[a,b]$,
so from $w$ we can reach some $d\in(a,b]$. Starting at $w$ on $C$
or at this contact $d$, go forward to $r$. This avoids the first
path, including when $d=r=b$ and the boundary portion is trivial.
The two access paths are disjoint off $C$ because they use different
groups. If both ends $u,w$ are hidden, their bags are distinct with
different neighborhoods, since bags with the same neighborhood
always belong to one group. The paths therefore lift, contradicting
the disjoint paths condition for $pu,wr$. For $r\in(p,a]$ reverse
the orientation and interchange $a,b$. This proves the claim.

There are no edges of $H$ between $R$ and $O$. By the claim the only
possible neighbors of $R$ outside it in $F$ are $a,b,p$. Deleting
these three vertices and using $|R|\ge2$ gives
$|O\setminus\{p\}|\le1$ by the separation hypothesis. If
$O\setminus\{p\}=\{s\}$, then $s$ has exactly the three neighbors
$a,b,p$ in $F$. But $p$ has at least two neighbors in $H$, all in
$\{a,b,s\}$, so it is adjacent to $a$ or $b$. This contradicts
independence of the neighborhood of $s$.

It remains that $O=\{p\}$. All matching ends except $p$ are then in
$[a,b]\subseteq I_p$, which contains only three matching ends.
Hence $k=2$, the extremes $a,b$ form the other matching edge, and
$p'\in(a,b)$. No negative edge lies entirely in $R$. Such an edge
would have to be $p'v$ with $v$ unmatched. If $v=u$ it contradicts
$P=\{p\}$, and otherwise $pu,p'v$ could replace $pp'$.
By the claim, every negative edge is therefore incident with $p$ or
is $ab$. Since $N_H(p)=\{a,b\}$, switching at $p$ leaves negative
edges only on the triangle $pab$. This gives the second conclusion
of Proposition~W.

\section{Restoring the graph and embedding it}

We are left with a representation in which all of $T$ lies on $C$.
No vertex in a bag is incident with a negative edge. Thus every bag
has the same external neighborhood in $F$ as in $H$, and this
neighborhood has size three by $3$-connectivity, since at least four
matching ends are visible.

For a fixed three-element neighborhood $S$, let $Z$ be the union
of all bags with this neighborhood. There is a vertex outside
$Z\cup S$ because $|T_0|\ge4$. If $|Z|\ge2$, the separation
hypothesis applied to $S$ forces exactly one such vertex $v$.
It has degree three and neighborhood $S$. All matching edges lie
in $S\cup\{v\}$, so at least one lies in $S$, contradicting
independence of the neighborhood of $v$. Thus $|Z|=1$. Restore the
single vertex and its three edges in each corresponding empty
triangular face, then delete unused clique edges. This embeds $H$
in the disk with the ends of negative edges still on its rim in
their original order.

In this order the ends of any two independent negative edges
alternate. Otherwise two disjoint arcs of the projection boundary
would lift to forbidden paths in $H$. In a collar outside the disk
assign a short interval to each vertex of $T$, with these intervals
pairwise disjoint. Place a separate point for each incident negative
edge on that vertex's interval, in the order in which the opposite
ends are encountered going forward around the rim from the vertex.
Join the vertex to these points by arcs in the collar meeting only at
the vertex. Two edges with a common end now also have alternating
points, since their order within the common interval agrees with the
order of their opposite ends. Independent pairs still alternate.

Write $m=|U|$. Each open arc between the two points of an edge
contains exactly one point of each other edge, hence $m-1$ points.
Thus paired points are $m$ positions apart, and the cyclic list of
edge names is a permutation repeated twice. Attach a M\"obius band
along the outer boundary of the collar. The ends of $m$ distinct
interval fibers of the band occur in exactly this order, as is seen
in a rectangle with opposite ends identified by a reflection.
Choose the attaching map to match the points and use these disjoint
fibers to complete the negative edges. The resulting surface is the
projective plane. This proves Proposition~W, completing the proof of Lemma~\ref{balanced} and hence of Theorem~\ref{main}.\hfill$\square$

\section*{Acknowledgment of AI assistance}
AI tools assisted with mathematical derivations, drafting, cross-checking and translation. This preprint presents a mathematical argument for review. It has not undergone external peer review or full formal verification.

\medskip
\noindent{\small \copyright\ 2026 Li Haoye. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International}.}
\end{document}